\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=157mm,textheight=239mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,enumitem,array,tabularx}
\usepackage[hyphens]{url}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{CrossRef}{HTML}{B51F38}
\definecolor{CiteLink}{HTML}{1753AE}
\definecolor{PaperLink}{HTML}{00734F}
\usepackage[colorlinks=true,linkcolor=CrossRef,citecolor=CiteLink,urlcolor=PaperLink,filecolor=PaperLink,bookmarksnumbered=true,bookmarksdepth=2]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}

\numberwithin{equation}{section}
\setlist{leftmargin=2em,topsep=3pt,itemsep=2pt}

\AtBeginDocument{%
  \setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\allowdisplaybreaks[2]
\title[Prime multiplicities in progression products]{A large prime of bounded multiplicity in a product\\ of terms in arithmetic progression}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\date{Revised version of the \href{https://www.alphaxiv.org/abs/2612.large-prime-bounded-multiplicity-arithmetic-progression}{alphaXiv preprint}, 15 December 2026}
\hypersetup{pdftitle={A large prime of bounded multiplicity in a product of terms in arithmetic progression},pdfauthor={Santiago Pineda Montoya},pdfsubject={Implications of Beal's conjecture, V}}
\begin{document}
\begin{abstract}
Write $v_p$ for the exponent of a prime $p$ in a nonzero integer. Let $D$ be the product of $k\ge4$ positive terms in a primitive arithmetic progression. Suppose some prime exceeding $k$ divides $D$. Under the dihedral height comparison used in the recent Beal preprint, we find a prime $p>k$ with $1\le v_p(D)\le23$. A second version of the comparison, shortening the one-layer frequency interval, lowers 23 to 20. The primes above $k$ need not occur to powers sharing a common divisor. We prove an explicit bound by averaging the losses from small primes and applying the comparison a second time to three terms that each contain a large prime. For signed progressions of sufficiently large length the argument tolerates omissions. In combination with Pratt's small-exponent theorem this removes the restriction on the exponent in his three asymptotic classifications. Under rational $abc$, if the retained proportion is at least $4/9$, the product is either $k$-smooth or has a prime above $k$ of multiplicity one. For $M$ the maximum absolute term this last assertion holds
unconditionally when $M\le k^{3-\delta}$ for any fixed $\delta>0$.
When $M\ge k^2$ in either range, a positive proportion of retained
terms supply such primes with logarithmic weight comparable to $\log M$.
The proof combines a second moment over small primes with two different
affine bounds according to the number of divisors above $\sqrt k$ among
the primes up to $k$. All conditional inputs are stated separately.
\end{abstract}
\maketitle
\markboth{Implications of Beal's conjecture, V}{Prime multiplicities in progression products}
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}
A prime larger than the length of a primitive progression can
divide at most one of its terms. Its multiplicity in the product
is therefore a local obstruction to being a perfect power.
We ask for an upper bound on at least one such multiplicity that
is independent of the initial term, the common difference and
the length.

For integers $d\ge1$, $k\ge4$ and $n$ with $\gcd(n,d)=1$, put
\[
 I_k=\{0,\ldots,k-1\},\qquad T_i=n+id,\qquad
 D(S)=\prod_{i\in S}T_i,\qquad D_k=D(I_k).
\]
Here $i\in I_k$ and $S\subseteq I_k$. We require $T_i\ne0$ for $i\in S$ whenever we consider $D(S)$. The full product is considered only when none of the terms is zero. Write $P^+(N)$ for the greatest prime divisor of $|N|$, with $P^+(\pm1)=1$. We call $N$ $k$-smooth when $P^+(N)\le k$, and write $v_p(N)$ for its exponent at $p$. Let $\operatorname{rad}(N)=\prod_{p\mid N}p$ for $N\ne0$. All
logarithms are natural. The indicator of a condition or set is denoted by $\mathbf1$.

\subsection{The question and earlier results}
Erd\H os problem 672~\cite{EP} asks whether $D_k$ can be a perfect power when $n>0$. Erd\H os and Selfridge~\cite{ES} excluded $d=1$. A natural extension with free common difference is the equation
\begin{equation}\label{eq:product}
 D(S)=bY^\ell,\qquad bY\ne0,\quad P^+(b)\le k,\quad \ell\ge2.
\end{equation}
Here $b,Y$ are integers and $\ell$ is an integer exponent.
For positive full products with $b=1$, Gy\H{o}ry, Hajdu and
Pint\'er~\cite{GHP} excluded the range $4\le k\le34$. Saradha
\cite[p.~402]{Sa} reviews the small-length results. Under the explicit inequality $c\le\operatorname{rad}(abc)^2$ for coprime positive $a+b=c$, her Corollary~1.3 bounds a prime exponent by 17. This stronger numerical bound for that equation requires a different hypothesis. Bennett and Siksek~\cite{BS} treat very large prime exponents for sufficiently large $k$. In the opposite range Pratt~\cite[Theorems 1.2, 1.4 and 1.5]{Pr} gives classifications for signed products, smooth coefficients and omissions when $\ell\le(\log\log k)^{1/5}$ and $k$ is sufficiently large. The implication of ordinary $abc$ for the boundedness of $k$ in the positive perfect-power question is already discussed in~\cite[p.~1]{Pr}.

We use a different obstruction. For $p>k$ a multiple of $p$ occurs in at most one position of the progression. A single large prime of low multiplicity therefore rules out a whole range of exponents, even when the small primes in the product have arbitrary multiplicity. The obstacle to invoking the statement of Beal's conjecture is that the three consecutive terms used in the sum $T_{j-1}+T_{j+1}=2T_j$ can all have simple prime factors. The dihedral estimates behind the proof proposed in~\cite{B} give a way to charge for those factors individually.

\subsection{Main results}
The input to the first two theorems is a comparison on a
six-point fibre, written $\mathcal H_L$ in
Hypothesis~\ref{hyp:height}. The parameter $L$ specifies the end of
the interval on which only one layer is measured. We use the
dihedral profile of OpenAI~\cite[\S4.1]{B} for $L=5$. For $L=4$
we require a separate instance of the spectral comparison in
\cite[Theorems 2.1 and 3.3]{SP}, retaining the dihedral map and
shortening that interval. The second inequality is not a numerical
consequence of the first. The formalization described in~\cite{Lean}
does not certify either instance. Neither argument invokes the
assertion about three perfect powers in~\cite[Theorem 1.1]{B}.

The next theorem takes the rational $abc$ conjecture as its only
conjectural input. This is the assertion that, given $\epsilon>0$,
a constant $K_\epsilon$ works in
\[
  c\le K_\epsilon\,\operatorname{rad}(abc)^{1+\epsilon}
\]
for all coprime positive integers $a+b=c$.

\begin{theorem}\label{thm:finite}
Let $n>0$ and $P^+(D_k)>k$. Under $\mathcal H_L$ there is a prime $p>k$ with
\[
  1\le v_p(D_k)\le m_L-1,\qquad
  m_5=24,\quad m_4=21.
\]
In particular~\eqref{eq:product} with $S=I_k$ implies $\ell<m_L$ under these assumptions.
\end{theorem}

For $d\ge2$ the large-prime condition holds by Shorey and Tijdeman's result as recorded in~\cite[Introduction]{LS}, or~\cite[eq.~(3)]{LS0}. For $d=1$ and $n>k$ it follows from Sylvester's theorem~\cite{Syl}, also stated in~\cite[eq.~(1)]{LS}. It cannot be deleted without a condition on $n,d$, as $n=d=1$ shows. For $d\ge2$ and $b=1$, the stronger profile leaves prime exponents only in
\[
                    \{2,3,5,7,11,13,17,19\}.
\]
This is a reduction of the remaining problem. We make no assertion that these exponents are excluded in all lengths.

\begin{theorem}\label{thm:signed}
For sufficiently large $k$ let $S\subseteq I_k$ have $|S|\ge0.995k$. Allow either sign of $n$. If $P^+(D(S))>k$, then under $\mathcal H_L$ some prime $p>k$ satisfies $1\le v_p(D(S))<m_L$.
\end{theorem}

\begin{theorem}\label{thm:abc}
Assume rational $abc$. Fix an integer $m\ge6$ and a number $\rho\le1$ satisfying
\[
                     \rho>\frac{3(m-1)}{m(m-3)}.
\]
For sufficiently large $k$ in terms of $m,\rho$, the conclusion of Theorem~\ref{thm:signed} holds with $m$ in place of $m_L$ and $|S|\ge\rho k$. In particular $m=6$ allows any fixed $\rho>5/6$.
\end{theorem}

For arbitrary omissions Corollary~\ref{cor:arbitrary} below goes further.
Once the retained proportion is at least $9/20$, it suffices to assume rational $abc$
to obtain multiplicity one whenever a prime above $k$ occurs.
The proof uses a succession of fixed forms and a variance estimate.
The preceding triple argument is included to isolate what can be
done with a single primitive sum at a time.

The separate preprint~\cite[Theorem A]{ABC} announces an effective
version of $abc$. No value for $K_\epsilon$ is required here.
Corollary~\ref{cor:pratt} uses Pratt's three classification theorems
in addition to the chosen multiplicity estimate.

\subsection*{Relation to earlier and concurrent work}
The condition on the large primes is strictly local. For instance,
orders $24$ and $25$ above the cutoff would preclude a common
power exponent already by coprimality, but would still violate
our bound under $\mathcal H_5$ if these were the only such orders.
Consequently the constants here and the bound for a common
exponent in~\cite[Corollary~1.3]{Sa} measure different quantities.
Pratt's small-exponent theorems~\cite{Pr} enter only in passing
to the asymptotic classifications. The companion
work~\cite{PaperX} instead bounds sparse sets of terms that
individually have high multiplicities. The two approaches permit
different missing factors. Neither argument by itself settles
all finite lengths for each small exponent.

The rational $abc$ input for the density estimate is kept explicit here.
For the scope of the formal results reported by OpenAI see
\cite{Scope383}. We do not rely on a verification of the
specialization to this argument.

\subsection{Proof strategy and dependencies}
Both spectral arguments use the same six rational directions,
called flags, in a projective line. Assigning positive weight to
a short flag even at a prime of multiplicity one reduces the cost
of the small primes. We compute every change in the constants when the frequency endpoint changes. The estimate for a single primitive sum is Lemma~\ref{lem:single}. A large prime from~\cite{LS} or~\cite[Theorem 4]{LNS} gives a lower bound for the largest term. Summation over a parity class of centres, followed by the prime bounds of Rosser and Schoenfeld~\cite{RS}, suffices at moderate lengths. At greater lengths the leading coefficient of this first estimate is too large. We then remove the smooth terms and reapply the estimate using the cofactor left after removing a large prime power.

For signed products we use Roth's theorem~\cite{Roth} in bounded blocks. The proof under $abc$ starts from the same combinatorial selection and uses an independent radical calculation. Section~\ref{sec:pratt} combines either signed result with~\cite{Pr}. This last step uses no new estimate on character sums.

\section{The two height inputs}\label{sec:height}
We give the comparison separately for the two frequency intervals. Decimal constants are exact rationals throughout.

\subsection{Marks and profiles}
Suppose $A=B+C$ is a primitive sum of nonzero rational integers, meaning pairwise coprimality, with $|A|\le\min(|B|,|C|)$. Put $H=\log\max(|A|,|B|,|C|)$. On the dihedral cover of~\cite[eqs.~(3.1)--(3.3)]{B} one takes all six points given by
\[
 r^2=-B/C,\qquad U^3=(1+r)/(1-r),\qquad
 P_U=[1-U:\zeta-\zeta^2U],
\]
where $\zeta$ is a primitive cube root of unity. The two choices of $r$ and the three choices of $U$ for each
give six marks. Since $A,B,C$ are nonzero we have $r\ne0,\pm1$.
The six flags are the rational lines $P_\omega$ for $\omega^6=1$. Their types are short for $\omega^3=1$ and long for $\omega^3=-1$. The marks $P_U$ are nonrational by~\cite[Lemma 3.1]{B}. Indeed $BC<0$ makes $r$ real and nonzero. A rational mark would force $|U|=1$ by conjugation, contrary to $|1+r|\ne |1-r|$.

Let $L=4$ or 5, and take
\[
 a_L(z)=2{\bf1}_{[1,2)}(z)+{\bf1}_{[2,L)}(z),\qquad
 dR(z)=dz/z^2,\qquad R=\int a_L\,dR=\tfrac32-1/L.
\]
Choose a finite Galois extension $E/\mathbb Q$ containing the
coordinates of all the marks and flags. At a finite place $v$
above $p$ normalize $v(p)=1$. A bar denotes the mean over the
six marks for one fixed embedding at $v$. We write
$\langle b_v\rangle_p=\sum_{v\mid p}[E_v:\mathbb Q_p]b_v/[E:\mathbb Q]$.
An unindexed bracket below denotes a lift. The local tests use a chart $P_U=[\alpha+s\beta']$ with $\alpha,\beta'$ a unimodular integral basis, $s$ integral, and a weight $w\ge0$ at the first line. We use positive weights only at the six flags. The tests depend on a lower bound $c$ for $v(s)$ and a lower bound $e\le c$ for $v(\partial s)$, where $\partial$ denotes the first-order coefficient of~\cite[\S4.3]{B}. Concretely it is the coefficient of $\xi=p-\langle p\rangle$ in the difference between the algebraic lift of $s$ and a compatible Teichm\"uller bracket $\langle s\rangle$, modulo $\xi^2$. Only the rules of~\cite[Lemma 4.1]{B} for this coefficient will be needed.

The gain $g_v$ is a local lower bound, for a fixed mark, on the
integrated pivot contribution after subtracting the flag charge
and dividing by $R$. We specify the admissible values in
\eqref{eq:isolated}--\eqref{eq:pair}. The charge per unit weight
is $S_0=\tfrac12\log(2/\sqrt3)$ for a short flag and
$S_1=S_0+\tfrac12\log3$ for a long flag~\cite[\S3.2]{B}.
The finite height correction of~\cite[Lemma 3.2]{B} is
\[
 \delta_v=\begin{cases}
 [\min\{v(1+r),v(1-r)\}-\min\{0,v(r)\}]/3 & p=2,\\
 \min\{1/2,v(1-U)\} & p=3,\ v(U)\ge0,\\
 0 & \text{otherwise}.
 \end{cases}
\]
We use the upper bounds $f_5=-.256040$ and $f_4=-.320000$
for the frequency constants $\Phi_L$ evaluated in the next subsection.

\begin{hypothesis}[$\mathcal H_L$]\label{hyp:height}
Assume the comparison of~\cite[eq.~(4.6)]{B} on the dihedral
fibre with profile $a_L$. Include the first-order rules, the
isolated, paired and dyadic tests, the ordinary and exceptional
contact bounds and the real estimate of
\cite[Lemmas 4.1, 4.2, 5.3, 6.1, 6.3, 7.2 and the estimates in \S6.3]{B}.

The precise comparison used is the following. For rates $\beta,\gamma\ge0$, write
\[
 \lambda_p=\beta v_p(B)+\gamma v_p(C)-
     \left\langle\overline{g_v+\delta_v}\right\rangle_p .
\]
Then
\begin{equation}\label{eq:main}
 \beta\log|B|+\gamma\log|C|<
 H/6+0.313+\tfrac14\log3+f_L+\sum_p\lambda_p\log p,
\end{equation}
provided $\Phi_L<f_L$ as evaluated below. We require the isolated gain and the paired gain specified in~\eqref{eq:isolated}--\eqref{eq:pair}, with one basis and weight per place and mark throughout the profile and with finite support for the nonzero weights.
\end{hypothesis}

For $L=5$, \eqref{eq:main} is the specialization of~\cite[eq.~(4.6), Lemma 7.2]{B} with the indicated archimedean bound. The $L=4$ hypothesis keeps the dihedral cover and changes the interval only. In particular it does not use the degree or the archimedean constant of the other cover in~\cite{B}.

\subsection{Profile constants}
Here are explicit details of the change to the frequency constant. With $F(t)=t\log t$ and $F(0)=0$, set $a=1/L$, $b=1/2$ and $\mathcal I=\{(a,b,1),(b,1,2)\}$. In the normalization of~\cite[\S4.2]{B}, put $\Gamma=\gamma_{\rm Euler}+\log(2\pi)$ and
\begin{align*}
 C_*&=\sum_{(l,h,u)\in\mathcal I}\frac{u^2}{2}
 [F(h)-F(l)-F(h-l)-(h-l)\Gamma]\\
 &\hspace{12mm}-F(1-a)+F(b-a)+F(1-b),\\
 D_+&=\sum_{\substack{(l,h,u)\in\mathcal I\\(j,t,v)\in\mathcal I}}
 \frac{uv}{4}[F(h+t)-F(h+j)-F(l+t)+F(l+j)].
\end{align*}
The intervals describe the reciprocal frequency $1/z$. The scalar overlap at $p$ in units of $\log p$ is
\[
 K_p=\sum_{h'\ge1}\sum_{\substack{(l,h,u)\in\mathcal I\\(j,t,v)\in\mathcal I}}
 uv\max\{0,\min(h/p^{h'},t)-\max(l/p^{h'},j)\}.
\]
In fact, for ratio $p^{h'}$ the reciprocal frequency of the higher slot lies in the intersection of $[l,h]/p^{h'}$ with $[j,t]$. Its length gives the scalar term after the Jacobian factor. Only $p^{h'}<L$ contributes. For $p=3$ this gives $2(1/3-1/L)$ directly. The constant to insert before rounding is
\[
 \Phi_L=\frac{C_*+D_++K_2\log 2+K_3\log 3}{2R}.
\]
Using $\Gamma>2.41509272$ from~\cite[\S4.2]{B} gives
\[
\begin{array}{c|ccc|rr}
 L&R&K_2&K_3&\text{upper bound for }\Phi_L& f_L\\\hline
 5 &13/10&13/20&4/15&-0.256040565&-0.256040\\
 4 &5/4&1/2&1/6&-0.320186022&-0.320000
\end{array}
\]
The integral evaluations check the arithmetic specialization of $\mathcal H_L$. The underlying analytical comparison remains an input.

\subsection{The tests}
A single frequency contributes one of two elementary minima,
according to the multiplicity of the profile. A pair of frequencies
related by a prime can give a better estimate. We state both bounds
because the improvement at two and three will affect the final
exponent cutoff.

For a flag of charge $S_{\rm f}\in\{S_0,S_1\}$ put
\[
 I_1(x)=\min(x/2,c-x/2),\qquad
 I_2(x)=\min(x,e,2c-x).
\]
By the local tests in~\cite[eq.~(4.9)]{B} we may use
\begin{equation}\label{eq:isolated}
 g_v=\frac{1}{R}\left(\int_1^2 I_2(wz)\frac{dz}{z^2}
       +\int_2^L I_1(wz)\frac{dz}{z^2}-S_{\rm f}w\right).
\end{equation}
When $w=0$ this equals $\min(0,e)/(2R)$. For a lower slot at $u\in(1,2)$ and an upper slot at $pu\in[2,L)$ one may instead replace $I_2(0)+I_1(0)/p$ against $du/u^2$ by
\begin{equation}\label{eq:pair}
 J_p(0;c,e)=\min\{c/p,e+1/p,2/p,e+(c+1)/p\}
\end{equation}
using~\cite[eq.~(4.10)]{B}. At 2 for $L=5$ we also use the extra slot at $4u$ in~\cite[eq.~(4.15)]{B} in a single case. All quantities in the minima and the flag charge are linear in the data $(c,e,w)$ for a fixed flag. Thus the isolated gain is superadditive in these data. At zero weight the charge vanishes and no flag is needed.

\section{A local estimate for one progression triple}
The estimate below turns the height of a single sum into a cost
assigned to its prime divisors. The three coefficients $a_A,a_B,a_C$
are kept separate because a term can occur as an endpoint in two
triples or as the centre of just one. Averaging with a common
coefficient would lose this distinction.

For the rest of the spectral argument write $m=m_L$. Use the constants
\begin{equation}\label{eq:rates}
\begin{array}{c|r|ccc|ccc|ccc}
 L&m&\beta&\gamma&\sigma&a_A&a_B&a_C&h_2&h_3&F_0\\\hline
 5&24&.14601&.05333&.03267&.257&.303&.246&.015&.390&.872\\
 4&21&.15390&.05196&.03919&.267&.323&.252&.052&.455&.912
\end{array}
\end{equation}
For $N\ne0$ set $\mathcal L_m(N)=\sum_{p\ge5,\ 1\le v_p(N)<m}\log p$.

\begin{lemma}\label{lem:single}
Assume $\mathcal H_L$. If $A=B+C$ is primitive with $0<A<|B|<C$, $C$ even and $B<0$, then
\begin{equation}\label{eq:single}
 \sigma\log C < F_0+
       a_A\mathcal L_m(A)+a_B\mathcal L_m(B)+a_C\mathcal L_m(C).
\end{equation}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:single}]
We show $\lambda_2\le h_2$, $\lambda_3\le h_3$ and $\lambda_p\le a_T$ for $p\ge5$ dividing $T$ to order less than $m$, with no positive loss otherwise. Let $j$ denote the order of the unique divisible term at a prime dividing $ABC$.

\paragraph{Ordinary primes.}
For $p\ge5$ the correction $\delta_v$ vanishes. If all terms are units, simple-root lifting gives gain zero as in~\cite[Lemma 5.3]{B}. If $p\mid A$, factoring $1-r^2=A/C$ gives $U$ or $1/U$ of valuation $j/3$. The coordinate change has unit determinant. By the tame derivative bound of~\cite[Lemma 4.1]{B}, a zero weight costs at most $(1-j/3)_+/(2R)$, where $x_+=\max(x,0)$. This is at most $a_A$ and vanishes for $j\ge3$.

For $B,C$ the same contact calculation as in~\cite[Lemma 5.3]{B} gives
$c=j/2$, $e=c-1$ on a short or long flag, respectively. Indeed $U^3-1=2r/(1-r)$ and $U^3+1=2/(1-r)$. Either $r$ or $1/r$ has valuation $j/2$, and the three relevant roots on reduction are distinct. The charge $S_{\rm f}$ is less than $.071921$ on the short flag and $.621227$ on the long flag~\cite[eq.~(5.4) and following estimates]{B}. For $0<w\le c/2$, put
\[
 z_1=\max(1,\min(2,e/w)),\qquad z_2=\max(2,\min(L,c/w)).
\]
On $[1,2)$ the two-layer minimum is $\min(wz,e)$, and the one-layer minimum changes at $c/w$. Direct integration yields
\begin{equation}\label{eq:gain}
 Rg_v=w\log z_1+e(1/z_1-1/2)
     +\tfrac{w}{2}\log(z_2^2/(2L))+c(1/z_2-1/L)-S_{\rm f}w .
\end{equation}

Use the following ratios $w/c$.
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{j=1,2}&\multicolumn{2}{c}{j=m\text{ or an increment}}\\
 L&B&C&B&C\\\hline
 5&5/17&0&1/2&.34\\
 4&1/3&0&1/2&.38
\end{array}
\]
For example, for $L=4$ and $j=1$ on $B$ the data are $c=1/2$, $e=-1/2$, $w=1/6$, $z_1=1$, $z_2=3$. Equation~\eqref{eq:gain} gives $g_v>-.16841$, whence $\lambda_p<.323$. With zero weight this particular cost would be $.35390$. The estimates for $j=1,2$ in both profiles are
\[
\begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{B\text{ loss at most}}&\multicolumn{2}{c}{C\text{ loss at most}}\\
 L&1&2&1&2\\\hline
 5&.303&.220&.246&.107\\
 4&.323&.245&.252&.104
\end{array}
\]
At $j=m$ equation~\eqref{eq:gain} gives $g_v/j>.1460389,.0537725$ on $B,C$ respectively for $L=5$, and $g_v/j>.1539614,.0519670$ for $L=4$. All four bounds exceed the target rates. With data $(c,e)=(1,1)$, the last two weight ratios give gains at least $2\beta,2\gamma$, by scaling the preceding calculation and increasing the derivative bound. For $2<j<m$ add $(j-2)/2$ such increments to the order-two test. For $j>m$ add $(j-m)/2$ to the order-$m$ test. Homogeneity and superadditivity of~\eqref{eq:isolated} prove the asserted loss bounds throughout. Increments here are decompositions of bounds for the same flag.

\paragraph{The prime two.}
Only $C$ is even. Write $z=1/r$. Then $v(z)=j/2$ and $U^3+1=-2z/(1-z)$. The contact calculation of~\cite[eq.~(6.1) and proof of Lemma 6.1]{B} gives $\delta_v=0$, $c=1+j/2$, $e=c-2$. In particular the logarithmic derivative of $z^2$ has valuation at least $-1$ and passing to $z$ costs one further unit. At $j=1,2,3$ equation~\eqref{eq:pair} with $p=2$ gives $0,1/2,1$ respectively over $1<u<2$, of measure $1/2$. For $L=5$ and $j=1$, the remaining slot $4u$ adds $1/4$ over $1<u<5/4$ by~\cite[eq.~(4.15)]{B}, giving gain at least $1/26$. At $j=2,3$ the remaining slot, when present, has nonnegative isolated gain. For $j=4$ use~\eqref{eq:gain} with $c=3,e=1,w=1/2$. This gives $g_v>4\gamma-h_2$ in each profile. The long-flag increments above apply from here. Thus $\lambda_2\le h_2$.

\paragraph{The prime three.}
In an integral chart with derivative bound $-\eta$ and $\eta\ge1/3$, we may set $c=w=0$. Replacing the isolated bound by~\eqref{eq:pair} over $1<u<L/3$ gives
\[
          g_v\ge-\frac{\eta}{2R}+\frac{1-3/L}{3R}.
\]
For units take $\eta=1/2$. For $3\mid A$ take $\eta=\max(1/2,3/2-j/3)$. Both follow from~\cite[eq.~(6.2) and the zero-weight tests before Lemma 6.4]{B}. If $3\mid C$ with $j=1,2$, $U$ reduces to $-1$ and we can take $\eta=3/2-j/2$ by the last paragraph of that lemma's proof. These give loss at most $h_3$ after adding the target when applicable.

Suppose $3\mid B$ and $j=1,2$. The three factors of $U^3-1$ have the same valuation $t=j/6$, since $v(U^3-1)=j/2<3/2$ and the roots have pairwise differences of valuation $1/2$. The correction is $t$, since the two entries of the row defining $P_U$ have minimum valuation $t$. The tame bound on $r$ gives $v(\partial r)\ge j/2-1$. Applying the polynomial rule to $(1-r)U^3=1+r$ gives $v(\partial U)\ge j/2-2$. Use the integral chart
\[
 s=\frac{\zeta-\zeta^2U}{1-U}=\zeta^2+\frac{\zeta-\zeta^2}{1-U}.
\]
By the polynomial rule on $s(1-U)=\zeta-\zeta^2U$, with $v(s-\zeta^2)=1/2-t$ and $v(\partial\zeta),v(\partial(\zeta^2))\ge-1/2$, we obtain
\[
 v(\partial s)\ge\min\{-1/2-t,j/2-2+1/2-2t\}=t-3/2.
\]
Consequently $\lambda_3\le j\beta-t+(3/2-t)/(2R)-(1-3/L)/(3R)<h_3$.

Finally, \cite[Lemma 6.3]{B} gives for $j\ge3$ on $B$ the data $c=j/2-3/2$, $e=\max(c-1,-1/2)$, $\delta_v=1/2$. At $j=3,4$ zero weight in isolation costs at most $1/(4R)$ before the correction. At $j>4$ start at order four and use the short increments. On $C$ the data are $c=(j-1)/2$, $e=c-1$, $\delta_v=0$. Start with zero weight at $j=3$ and use the long increments. It suffices that
$\max\{4\beta-1/2+1/(4R),3\gamma\}<h_3$, which holds.

\paragraph{Collecting the terms.}
Since $|B|>C/2$, it remains to check
\[
 \beta+\gamma-1/6>\sigma,\qquad
 .313+f_L+(1/4+h_3)\log 3+(\beta+h_2)\log 2<F_0.
\]
These inequalities and~\eqref{eq:main} give~\eqref{eq:single}.
\end{proof}

\section{All positive lengths}\label{sec:pos}
\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Fix one of the two profiles. Suppose for a contradiction that $P^+(D_k)>k$ and every prime $p>k$ in $D_k$ has order at least $m=m_L$. Such a prime is coprime to $d$ and divides exactly one term since two indices differ by less than $p$. Write $M=T_{k-1}$, $h=\log M$, and $x=\log k$.

\par\smallskip\noindent\textit{The large prime and the centres.}\quad
In particular $M>k^m$. We claim
\begin{equation}\label{eq:max}
 M\ge q_k^m,\qquad q_k=\min\{p\text{ prime}:p>2k\}.
\end{equation}
For $d>2$ use the theorem of Laishram and Shorey~\cite[Theorem 1]{LS}. Its exceptions with $k\ge4$ are \[
 (n,d,k)\in\{(1,3,4),(1,13,4),(3,11,4),(1,3,10)\},
\]
all violating $M>k^m$. For $d=2$ the first term is odd and $n>k^m-2k>4k$. The theorem of Laishram, Nair and Shorey~\cite[Theorem 4]{LNS} gives a prime greater than $4.7k$, since every exception has first term at most 243. For $d=1$ use the first $u=\lfloor k/2\rfloor$ odd terms, of step two and first term greater than $k^m-k$. The same theorem gives a prime greater than $4.7u$, which suffices for $k=4$ and $k\ge6$. For $k=5$ a prime greater than $9.4$ is at least 11.

Choose a parity of $j\in[1,k-2]$ so that $T_{j-1}$ and $T_{j+1}$ are odd. For odd $d$ take centres with even $T_j$ and for even $d$ either parity works. Call the set $J$, with $N=|J|\ge N_0=\lfloor(k-2)/2\rfloor$. Then
\[
            A=T_{j-1},\qquad B=-T_{j+1},\qquad C=2T_j
\]
satisfy Lemma~\ref{lem:single}. Indeed adjacent terms are coprime and any common divisor of the two odd ends divides 2.

Put $a=a_A+a_B+a_C$, $u=a_A+a_B-a/2$. Thus $(a,u)=(.806,.157)$ for $L=5$ and $(.842,.169)$ for $L=4$. For $5\le p\le k$ let $f_p=\lfloor(k-1)/p\rfloor$ and set
\[
 W_k=\sum_{5\le p\le k}\left(\tfrac a2(f_p+1)+u{\bf1}_{2\mid f_p}\right)\log p,
\]
with the sum over primes. The indices with $p\mid T_i$ form at most one class modulo $p$, of size at most $f_p+1$, and alternate in parity. Each such index of centre parity costs at most $a_C$ and one of opposite parity costs at most $a_A+a_B$. Hence two consecutive indices in the class cost at most $a$. For an unmatched index the maximum is $a/2+u$. This proves that $W_k$ bounds the total weighted loss from these primes.

In increasing order $j_r$ of $J$ we have $T_{j_r}\ge j_rM/(k-1)$ and $j_r\ge2r-1$. Averaging~\eqref{eq:single} and using monotonicity of the average of the first $N$ increasing terms gives
\begin{equation}\label{eq:finite}
 \sigma\left(h+\frac1{N_0}\sum_{r=1}^{N_0}\log\frac{2(2r-1)}{k-1}\right)
 < F_0+W_k/N_0 .
\end{equation}
\paragraph{A short interval calculation for $4\le k<100$.}
We give one lower bound for each of eighteen intervals. For
$u_0\le k\le v_0$ write $J_0=\lfloor(u_0-2)/2\rfloor$. The quantity
$W_k$ is nondecreasing. Indeed, when $f_p$ increases by one the
coefficient changes by $a/2+u$ or $a/2-u$, both positive. A new prime
enters with a positive coefficient. Also $q_k\ge q_{u_0}$ and
$N_0\ge J_0$. The average of $\log(2r-1)$ increases with the number
of terms. Thus the left side of~\eqref{eq:finite} minus its right
side is bounded below by
\[
 D_L(u_0,v_0)=\sigma\left(m\log q_{u_0}+
  \frac1{J_0}\log\frac{(2J_0)!}{J_0!(v_0-1)^{J_0}}\right)
 -F_0-\frac{W_{v_0}}{J_0}.
\]
Here $\prod_{r=1}^{J_0}2(2r-1)=(2J_0)!/J_0!$. Each pair of final
columns gives strict integer lower bounds on $1000D_5$ and
$1000D_4$, respectively.
\[
\begin{array}{rrr|rr@{\qquad}rrr|rr}
u_0&v_0&q_{u_0}&5&4&u_0&v_0&q_{u_0}&5&4\\\hline
4&5&11&84&84&23&28&47&28&38\\
6&6&13&478&506&29&34&59&73&86\\
7&7&17&138&146&35&40&71&160&178\\
8&10&17&374&398&41&46&83&132&149\\
11&12&23&143&156&47&56&97&15&28\\
13&14&29&198&215&57&68&127&6&19\\
15&16&31&262&282&69&78&139&110&129\\
17&19&37&59&68&79&91&163&21&35\\
20&22&41&327&352&92&99&191&366&398
\end{array}
\]
For example, $[4,5]$ has $J_0=1$, $W_5=(a/2+u)\log5$ and
the factorial ratio is $1/2$. In every row the primes are found by
trial division through the square root. Reduce each logarithm to
$1\le t\le2$ by inversion and extraction of powers of two. For
$r=(t-1)/(t+1)$, integration of a geometric series gives
\[
 0\le\log t-2\sum_{i=0}^{11}\frac{r^{2i+1}}{2i+1}
 \le\frac{2r^{25}}{25(1-r^2)} .
\]
Use lower endpoints for the positive terms and upper endpoints for
the subtractions. Every entry is positive, contradicting
\eqref{eq:finite} throughout these intervals.

\par\smallskip\noindent\textit{Controlling the loss beyond the finite range.}\quad
The floor functions in $W_k$ record the number of terms in a
residue class. For larger $k$ we absorb their main contribution
into a factorial and estimate the endpoint losses by the prime
counting bounds of Rosser and Schoenfeld.

For $k\ge100$, using $2r-1\ge r$, $\log(N_0!)\ge N_0\log N_0-N_0$ and $2N_0\ge k-3$ yields
\begin{equation}\label{eq:avg}
 \sigma(h-1.03)<F_0+W_k/N_0,
\end{equation}
since $\log((k-1)/(k-3))\le\log(99/97)<.03$. Write $\vartheta(y)=\sum_{p\le y}\log p$. As $f_p=1$ for $k/2<p<k$,
\[
 W_k\le \tfrac a2\sum_{5\le p\le k}f_p\log p+
          \tfrac a2\vartheta(k)+u\vartheta(k/2)+u\log k .
\]
The last term allows $p=k$. Here and below $\pi(t)$ counts primes at most $t$. The first sum without $a/2$ is at most $\log((k-1)!)-\sum_{p=2,3}v_p((k-1)!)\log p$. Integrate $\log t$ from 1 to $k$ for the upper bound $kx-k+1$ on the factorial logarithm. Legendre's digit-sum formula gives $v_p((k-1)!)\ge(k-p)/(p-1)-x/\log p$. Substitution bounds the sum by
\[
 k(x-2.24)+2x+4,
\]
since $k(1+\log 2+\tfrac12\log3-2.24)>1+2\log2+\tfrac32\log3-4$. By~\cite[Theorem 9]{RS}, $\vartheta(t)<1.01624t$. With $b_5=.826$ and $b_4=.858$, we have $2.24a-1.01624(a+u)>b_L$. Division by $(k-3)/2$ therefore gives
\begin{equation}\label{eq:tail}
 W_k/N_0\le ax-b_L+E(k),\qquad
 E(k)=\frac{(5a+2u)\log k+4a-3b_L}{k-3}.
\end{equation}
The function $E$ decreases for real $k\ge100$, by differentiation. For each interval $[v,w]=[100,1000],[1000,10^6]$ we have $a>m\sigma$ and
\[
 E(v)+(a-m\sigma)\log w
 <\sigma(m\log2-1.03)-F_0+b_L.
\]
Equations~\eqref{eq:avg} and~\eqref{eq:tail} now contradict $h>m\log(2k)$ on both intervals.

\par\smallskip\noindent\textit{The second use of the triple estimate.}\quad
For very long progressions the first average bounds the largest
term but does not give a contradiction. We use this bound to select
a triple in which each term already contains a large prime power.
The small primes can then divide only a much smaller cofactor.

For $k\ge10^6$ the estimates so far give
\begin{equation}\label{eq:upper}
 h-mx<\tau_L x+2.50,\qquad
 \tau_5=.672,\qquad \tau_4=.490 .
\end{equation}
Indeed $a/\sigma<m+\tau_L$ and $(F_0-b_L+E(10^6))/\sigma+1.03<2.50$.

Call an index smooth if $T_i$ is $k$-smooth. For each $p\le k$ dividing the product delete one index with maximal $p$-adic order. Among the remaining indices at most $\lfloor(k-1)/p^b\rfloor$ are divisible by $p^b$, for each $b\ge1$. This follows by deleting the selected index from the unique residue class whenever the class is nonempty. The product of the small-prime parts of the remaining terms thus divides $(k-1)!$. Each $i\ge1$ satisfies $T_i\ge M/(k-1)>k^{m-1}$. The total number of smooth indices is at most
\[
 1+\pi(k)+\frac{k}{m-1}<.17k,
\]
using $\pi(k)<1.25506k/\log k$ from~\cite[eq.~(3.6)]{RS}. A smooth index spoils at most two centres of the chosen parity. Since $N>.34k$, some centre has three non-smooth terms.

For each such term a prime above $k$ occurs to order at least $m$. Its small-prime part is therefore at most $M/k^m$. In~\eqref{eq:single} all three logarithmic losses $\mathcal L_m$ are at most $h-mx$, since the extra factor 2 is immaterial. Also $\log(2T_j)>h-x$. Hence
\[
 \sigma(m-1)x<F_0+(a-\sigma)(h-mx)
             <F_0+(a-\sigma)(\tau_L x+2.50).
\]
In each profile $[\sigma(m-1)-(a-\sigma)\tau_L]\log(10^6)>F_0+2.50(a-\sigma)$, a contradiction. This proves Theorem~\ref{thm:finite}, since in~\eqref{eq:product} every prime above $k$ occurs to an order divisible by $\ell$.
\end{proof}

\section{Signed progressions and omissions}\label{sec:signed}
A triple of consecutive terms can have a very large smooth
part at one of its positions. We therefore seek three retained
indices in arithmetic progression
with bounded spacing. Bounded spacing controls the common divisor
of the endpoints, while the choice of one sign lets us use the
same positive triple estimate as before.

Fix an integer $m\ge6$. In the spectral application $m=m_L$,
and in the argument from $abc$ we take $m$ as in
Theorem~\ref{thm:abc}. Presume $P^+(D(S))>k$ and that each such prime has order at least $m$ in $D(S)$. Uniqueness of the index divisible by such a prime is unchanged for signed terms. Write $M=\max_{i\in I_k}|T_i|$ and $h=\log M$. Thus $h>m\log k$. If a term were zero then $d=1$ by primitivity and $M<k$, a contradiction. Define
\[
 s_i=\prod_{p\le k}p^{v_p(T_i)} .
\]

\begin{lemma}\label{lem:selection}
Let $I$ be either $I_k$ or the set of indices of odd terms. If $|S\cap I|\ge(\alpha-o(1))|I|$ for some fixed $\alpha>0$, then for any $t>1/\alpha$ there is a positive proportion of indices in $S\cap I$ with
\[
        s_i\le k^t,\qquad |T_i|\ge c_0 M,
\]
for some $c_0>0$ depending only on $\alpha,t$. For sufficiently large $k$, three such indices can be chosen in arithmetic progression with bounded common difference and with the same sign of $T_i$.
\end{lemma}
\begin{proof}[Proof of Lemma~\ref{lem:selection}]
The set $I$ has size $N\ge\lfloor k/2\rfloor$. In its natural order the terms form a primitive progression of common difference $d$ or $2d$. In the second case they are odd. Remove one maximal index per prime $p\le k$ as in Section~\ref{sec:pos}, at most $\pi(k)=o(k)$ indices. The product of the remaining $s_i$ divides $(N-1)!$, so at most $N/t$ of them exceed $k^t$. Before imposing the size restriction on $T_i$, at least $(\alpha-1/t-o(1))N$ indices remain.

For any $0<c_0<1/2$, the existence of a term of absolute value less than $c_0M$ implies $(k-1)d>(1-c_0)M$. At most $1+2c_0(k-1)/(1-c_0)$ terms then lie in $(-c_0M,c_0M)$. Choose $c_0$ sufficiently small and retain a positive proportion. One sign occurs on at least half of this set. For this sign, fix a density $\eta>0$ in $I_k$ that holds for all sufficiently large $k$. By Roth's theorem there is a fixed length $B$ such that density at least $\eta/2$ in a block of length $B$ guarantees a nonconstant three-term progression. Partition $I_k$ into such blocks, discarding a remainder of length less than $B$. At least one block has the required density once $k$ is large. The index difference is at most $B$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signed}]
Take $m=m_L$ and let $I$ consist of the odd terms. At most $.005k$ indices have been omitted, so we may take $\alpha=.99$. Since $(a-\sigma)/(.99\sigma)<m$, choose $1/.99<t<m$ with $(a-\sigma)t/\sigma<m$. Apply Lemma~\ref{lem:selection}. Reverse the three absolute values if necessary to write them as $u<v<w$ with $u+w=2v$. Their end gcd $g=\gcd(u,w)$ is odd and divides twice the bounded index difference, because $\gcd(u,d)=1$. Thus $g=O(1)$ and $g\mid v$. The normalized primitive triple
\[
                   A=u/g,\qquad B=-w/g,\qquad C=2v/g
\]
satisfies Lemma~\ref{lem:single}. Its $\log C$ is $h+O(1)$. For large $k$ the division removes only primes at most $k$. Since all primes above $k$ in the retained terms have order at least $m$, their contributions vanish in $\mathcal L_m$. We obtain
\[
                   h\le (at/\sigma)\log k+O(1).
\]
If one of the selected terms is smooth then $c_0 k^m<s_i\le k^t$, impossible for large $k$. Every selected term therefore satisfies $s_i\le M/k^m$. Reapplying the same inequality gives
\[
        \sigma h\le a(h-m\log k)+O(1).
\]
Combining the two estimates forces $m\le (a-\sigma)t/\sigma+o(1)$, the desired contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:abc}]
Take $I=I_k$, $\alpha=\rho$ in Lemma~\ref{lem:selection} and fix $t>1/\rho$ with $3(m-1)t<m(m-3)$. Again order the absolute values as $u<v<w$ and take $g=\gcd(u,w)=O(1)$. The normalized sum $u/g+w/g=2v/g$ is primitive.
Even when $g$ is even, $g$ divides $2v=u+w$, which is all we need. For each of the three terms,
\[
 \operatorname{rad}(T_i)\le s_i(|T_i|/s_i)^{1/m}
                   \le k^{t(1-1/m)}M^{1/m}.
\]
Taking the radical of the product of the three normalized summands introduces at most an extra factor 2. Rational $abc$ gives
\[
 \big(1-3(1+\epsilon)/m\big)h
 \le 3(1+\epsilon)t(1-1/m)\log k+O_\epsilon(1).
\]
At $\epsilon=0$ the coefficient on the left multiplied by $m$ exceeds the coefficient on the right. The strict inequality persists for a fixed sufficiently small positive $\epsilon$. Since $h>m\log k$, this is impossible for large $k$.
\end{proof}

\begin{corollary}\label{cor:density}
Under rational $abc$, if $M\ge k^{6+\delta}$ for any fixed $\delta>0$, then at least $(1/6-o(1))k$ distinct indices of a primitive signed progression have a prime $p>k$ of order at most five and at least one.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:density}]
If the assertion fails along a sequence, delete those indices. A fixed proportion greater than $5/6$ remains. By Theorem~\ref{thm:abc} the retained product is $k$-smooth for large $k$. Yet after deleting at most $\pi(k)$ more indices its absolute value is at most $(k-1)!$. All but $o(k)$ terms have absolute value at least $M/k$ by the elementary interval count in Lemma~\ref{lem:selection} with $c_0=1/k$. The logarithm of that product is at least $(5/6-o(1))k(5+\delta)\log k$, a contradiction.
\end{proof}

\subsection{A height-dependent density bound}
\begin{corollary}\label{densityheight}
Assume rational $abc$. Let $m\ge4$ be an integer and let
$\lambda>3(m-1)/(m-3)$. In primitive signed progressions of length
$k$ with $M\ge k^\lambda$, the number of indices $i$ for which
some $p>k$ satisfies $1\le v_p(T_i)<m$ is at least
\[
 \left(1-\frac{3(m-1)}{(m-3)\lambda}-o(1)\right)k
 \qquad (k\longrightarrow\infty).
\]
The primes witnessing different indices are distinct.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{densityheight}]
A zero would imply $d=1$ and $M<k$. Suppose along a sequence the
complementary set $S$ has density at least a fixed
$\rho>3(m-1)/((m-3)\lambda)$. Choose
\[
             1/\rho<t<\lambda(m-3)/(3(m-1)).
\]
Lemma~\ref{lem:selection} uses only the factorial divisibility,
interval count and Roth's theorem. It applies also for $m=4,5$
and in the absence of any prime above $k$ on $S$.
For the three selected terms each prime above $k$, if present,
has order at least $m$. Thus their radicals satisfy the same upper
bound as in the proof of Theorem~\ref{thm:abc}. With
$h=\log M\ge\lambda\log k$, the resulting inequality implies
\[
 \lambda(1-3(1+\epsilon)/m)
    \le 3(1+\epsilon)t(1-1/m)+o(1)
\]
for every fixed sufficiently small $\epsilon>0$. The strict choice
of $t$ contradicts this for some positive $\epsilon$.
Finally $p>k$ cannot divide two terms since it is prime to $d$
and their index difference is smaller than $p$.
\end{proof}
For example, $m=6$ and $\lambda=6$ give proportion $1/6$
even at $M=k^6$. At $m=4$, heights $M\ge k^{12}$
give proportion at least $1/4-o(1)$ with multiplicity at most three.

\subsection{A simple large prime after arbitrary deletions}\label{sec:blocks}
The triple estimate above retains explicit information about the
particular radical inequality used. For an asymptotic result one can
instead let the number of linear factors be an arbitrarily large
\emph{fixed} integer. This changes both the multiplicity and the
density. We give the details since applying a binary-form estimate
directly with degree $k$ would require uniformity in the form.

\begin{theorem}\label{thm:one}
Assume rational $abc$. Write
\[
 A_0=\frac{13+\sqrt{17}}{38},\qquad
 J=\{i\in I_k:\text{some prime }p>k\text{ has }v_p(T_i)=1\}.
\]
In primitive signed progressions with $M\ge k^2$,
\[
 |J|\ge (1-A_0-o(1))k .
\]
More generally, for fixed $\lambda>1$ and $M\ge k^\lambda$,
if $\alpha$ is any limit point of $1-|J|/k$ as $k\to\infty$, then
\begin{equation}\label{eq:concentrate}
 \lambda\alpha\le \tfrac12+\tfrac12\alpha+
                   \sqrt{\alpha(1-\alpha)/8},
 \qquad \lambda\alpha\le1 .
\end{equation}
The bounds persist if primes dividing a prescribed nonzero integer
$B_k$ with $\log\operatorname{rad}(B_k)=o(k\log M)$ are disallowed.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:one}]
Put $h=\log M$. No term is zero since $M>k$.
We first prove the uniform estimate
\begin{equation}\label{eq:deficit}
 \sum_{i=0}^{k-1}\big(h-\log\operatorname{rad}(T_i)\big)=o(kh).
\end{equation}
The ingredient is the classical binary-form consequence of $abc$
recorded in Granville~\cite[Theorem~5]{Granville}, following
Elkies and Langevin. For each fixed squarefree homogeneous integral
form $f$ of degree $b$ and coprime $u,v$ with $f(u,v)\ne0$ it gives
\[
 \log\operatorname{rad}(f(u,v))\ge
 (b-2-\epsilon)\log\max(|u|,|v|)-O_{f,\epsilon}(1).
\]
To see the origin of the loss two, choose a rational Belyi map
$P/Q$ of degree $D$ carrying the roots of $f$ to $0,1,\infty$ and
branched only there, as in~\cite[\S3]{Granville}. The three fibres
have $D+2$ distinct points in total by Riemann--Hurwitz.
Use relatively prime homogeneous representatives of degree $D$.
The radical of $PQ(P-Q)$ has $f$ as a factor up to a constant and
its other factors have total degree $D+2-b$. At a primitive input
of height $H$ the common divisor of $P,Q$ is bounded in terms of their
resultant. Their maximum absolute value is $\gg H^D$ by compactness
on the real unit square boundary. Applying rational $abc$ to
$P=(P-Q)+Q$ and removing the other factors gives the exponent
$D/(1+\epsilon')-(D+2-b)\ge b-2-\epsilon$ for $\epsilon'$ small.
Any remaining input on the three fibres with $f\ne0$ is among finitely
many rational directions, which can be absorbed in the constant.

Fix $b\ge4$ and apply this assertion with $\epsilon=1$ and
$f(U,V)=\prod_{j=0}^{b-1}(U+jV)$ at $(T_a,d)$ in a block starting at
$a$. Its factors have distinct rational roots and the input is primitive.
Fix $0<\delta<1/2$ and discard the incomplete last block and blocks
meeting $|T_i|<\delta M$. The latter indices are consecutive. If
there is one then $(k-1)d>(1-\delta)M$, so at most
$1+2\delta(k-1)/(1-\delta)$ indices meet this inequality. Completing
their end blocks costs at most $2b$ further positions. Each remaining
block has sum of deficits at most $3h+O_{b,\delta}(1)$, since the
product of the individual radicals dominates the radical of the product.
Every other deficit lies in $[0,h]$. After division by $kh$ the upper
limit is at most $3/b+2\delta/(1-\delta)$. First let $k$ tend to
infinity with the form fixed, then let $b$ grow and $\delta$ decrease.
This proves~\eqref{eq:deficit} without any bound on the Belyi degree
as $b$ varies.

For each $i$ partition the prime divisors into small primes $p\le k$,
large primes of order one not dividing $B_k$, and the rest. Denote the
sum of logarithms in the first two parts by $L_i$ and $U_i$,
respectively. The sum of logarithms of repeated primes of an integer
is bounded by the difference between its log absolute value and its
log radical. Also a prime above $k$ divides at most one term. Thus
\begin{equation}\label{eq:simplemass}
 0\le \sum_i(h-L_i-U_i)
 \le 2\sum_i(h-\log\operatorname{rad}(T_i))+
                  \log\operatorname{rad}(B_k)=o(kh).
\end{equation}
This is also a mass formula on every subset, since every summand
is nonnegative. For instance, on the full progression it gives
\[
 \sum_i U_i=kh-k\sum_{\substack{p\le k\\p\nmid d}}\frac{\log p}{p}
             +o(kh)
\]
by counting residue classes, with error $O(\sum_{p\le k}\log p)=O(k)$.
The estimates on prime sums here and below follow from the prime
number theorem by partial summation.

Write $E$ for the indices with $U_i=0$ and $\alpha_k=|E|/k$.
On $E$, \eqref{eq:simplemass} gives
$\alpha_k kh\le\sum_{i\in E}L_i+o(kh)\le k\log k+o(kh)$.
This proves the second inequality in~\eqref{eq:concentrate}.
It gives $\alpha=0$ if $h/\log k\to\infty$.
For the other inequality one can thus restrict to a subsequence
with $h/\log k$ bounded whenever $\alpha>0$.

Use the uniform probability measure on $I_k$ and set
\[
 W_i=\frac1{\log k}\sum_{\substack{p\le\sqrt k\\p\mid T_i}}\log p .
\]
Then $\mathbb E W\le1/2+o(1)$ and
$\operatorname{Var}W\le1/8+o(1)$, uniformly in the progression.
Indeed for $p\nmid d$ the divisibility probability is $1/p+O(1/k)$.
For distinct such primes $p,q$ the joint probability is
$1/(pq)+O(1/k)$ by the Chinese remainder theorem.
Primes dividing $d$ have identically zero indicator.
The off-diagonal error is
$O((\sum_{p\le\sqrt k}\log p)^2/(k\log^2 k))=o(1)$.
The diagonal contribution is at most
\[
 \frac1{\log^2 k}\sum_{p\le\sqrt k}(\log p)^2(1/p+O(1/k))
 =\tfrac18+o(1).
\]
The contribution of $\sqrt k<p\le k$ over \emph{all} indices is
at most $(1/2+o(1))k\log k$. On the small primes use
$\mathbb E(\mathbf1_E W)\le\alpha_k\mathbb E W+
\sqrt{\alpha_k(1-\alpha_k)\operatorname{Var}W}$.
Inserting these estimates into the sum over $E$ proves the first
inequality. At $\lambda=2$ either $\alpha\le1/3$ or squaring
$3\alpha-1\le\sqrt{\alpha(1-\alpha)/2}$ gives
$19\alpha^2-13\alpha+2\le0$. Its upper root is $A_0$.
\end{proof}

\begin{proposition}\label{prop:cap}
In the notation of Theorem~\ref{thm:one}, for every fixed
$0<t\le1/2$ one also has
\[
 \lambda\alpha\le 1-(1-\alpha)\mu(t)
              +\sqrt{\alpha(1-\alpha)V(t)},
\quad
 \begin{aligned}
 \mu(t)&=t(1+\log(1/(2t))),\\
 V(t)&=t^2(1/2+\log(1/(2t))).
 \end{aligned}
\]
In particular $\lambda\ge2$ implies $\alpha<9/20$.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:cap}]
Use the weight $w_p=\min(\log p/\log k,t)$ for $p\le\sqrt k$
and zero above. On $E$ use the weighted sum and charge
\emph{all} remaining weight, including the excess on capped primes,
over the entire progression. The mean of the weighted sum is at
most $\mu(t)+o(1)$ and the mean of the remaining part of
$L_i/\log k$ is at most $1-\mu(t)+o(1)$. Both are upper bounds
obtained by including all primes, even those dividing $d$, in the bounding sums.
The variance of the weighted sum is at most $V(t)+o(1)$ by the
same pair count. Explicitly, partial summation gives
\[
 \sum_{p\le\sqrt k}\frac{w_p^j}{p}
 =\int_0^{1/2}\min(v,t)^j\frac{dv}{v}+o(1)
 =\frac{t^j}{j}+t^j\log(1/(2t))+o(1)
 \quad(j=1,2).
\]
The covariance estimate in the preceding proof now gives the claim.

For the strict numerical comparison take $t=3/8$.
Write $L=\log(4/3)$, so $\mu=3(1+L)/8$ and
$V=9(1/2+L)/64$. At $\alpha=9/20$ the proposed inequality
with $\lambda=2$ would require $11\mu-2\le\sqrt{99V}$.
In fact $11\mu-2>0$ and $(11\mu-2)^2>99V$.
For a rational check use $287682/10^6<L<287683/10^6$,
obtained from the first four terms of
$2\sum_{j\ge0}7^{-2j-1}/(2j+1)$ and a tail at most
$2/(9\cdot7^9(1-7^{-2}))$. Substitution of the lower endpoint
on the left and the upper on the right already proves the strict
comparison. The function
$1-(1-\alpha)\mu+\sqrt{\alpha(1-\alpha)V}-2\alpha$
is concave and positive at zero. Since it is negative at $9/20$,
it stays negative thereafter.
\end{proof}

\begin{corollary}\label{cor:arbitrary}
Assume rational $abc$ and fix $\rho\ge9/20$. For all sufficiently large
$k$, every retained product $D(S)\ne0$ with $|S|\ge\rho k$ is
either $k$-smooth or has a prime above $k$ of order exactly one.
Consequently~\eqref{eq:product} forces $k$-smoothness for every
$\ell\ge2$ in this range. With $M\ge k^2$, even allowing
$\log\operatorname{rad}(b)=o(k\log M)$ makes $D(S)=bY^\ell$
impossible for $\ell\ge2$.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:arbitrary}]
For $M<k^2$ every prime above $k$ occurs at most once in the whole
nonzero product. For $M\ge k^2$ the retained set meets $J$ for large
$k$, by Proposition~\ref{prop:cap}. Indeed an infinite sequence
of failures would have a subsequence with limiting exceptional
density at least $9/20$. For the last assertion take $B_k=b$. A witnessing prime
is absent from $b$ and occurs at just one retained position, which
contradicts divisibility of its order by $\ell$.
\end{proof}

This argument does not classify the smooth progressions.
Pratt's input is still needed for the precise lists below. The
choice $9/20$ comes from a capped second moment. We do not claim it is optimal.

\subsection{A two-prime majorant and an unconditional height range}
We next use the number of prime factors exceeding $\sqrt k$, in
addition to their logarithms. The bounds are uniform in the initial
term, step and deleted positions.
\begin{theorem}\label{thm:four}
Suppose $M\ge k^2$. Let $U_i$ be the sum of $\log p$ over primes
$p>k$ of order exactly one in $T_i$ with $p\nmid B_k$, where
$\log\operatorname{rad}(B_k)=o(k\log M)$ for nonzero integers $B_k$.
Assume either rational $abc$ or, for some fixed $\delta>0$,
$M\le k^{3-\delta}$. With $b=131/160$,
\[
\begin{split}
 &\lim_{\tau\downarrow0}\limsup_{k\to\infty}
 \frac1k\#\{i: U_i\le\tau\log M\}\\
 &\quad\le \frac{43}{400}+\frac12(b-\tfrac12)
   +\frac9{80}\log(2b)+\frac9{10}(1-b)
   -\frac{43}{200}\log(1/b)
 < \frac{443}{1000}.
\end{split}
\]
At retained density at least $4/9$, a positive proportion of the
original $k$ positions are therefore retained and each carries
simple primes above $k$ of total logarithmic weight $\gg\log M$.
More precisely at least $k/2000$ retained positions satisfy
$U_i>(\log M)/2000$ for all sufficiently large $k$.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{thm:four}]
Put $h=\log M$ and $L_i=\sum_{p\le k,\,p\mid T_i}\log p$.
The first step is
\begin{equation}\label{eq:fourmass}
 \sum_i(h-L_i-U_i)=o(kh),\qquad h-L_i-U_i\ge0 .
\end{equation}
Under $abc$ this is \eqref{eq:simplemass}. We give the
unconditional proof for $M\le k^{3-\delta}$. It suffices to
recover \eqref{eq:deficit}. The loss from replacing $h$ by
$\log|T_i|$ sums to $o(kh)$ by the small-term estimate used there.
Indeed discard terms of size below $\eta M$, at most
$1+2\eta(k-1)/(1-\eta)$ terms for $0<\eta<1/2$. The
others lose at most $\log(1/\eta)$ each. Let $\eta$ decrease
after taking the upper limit.

For primes $p\le k$ the loss from repeated factors is at most
\[
 \sum_{p\le k}\log p
 \sum_{\substack{j\ge2\\p^j\le M}}(k/p^j+1)
 \ll k+\pi(k)h=O(k).
\]
Indeed primes dividing $d$ divide no term, and the remaining
congruences occupy one residue class each. A term containing the
square of a prime above $k$ is of the form $\pm a v^2$ with
$1\le a\le D=M/k^2$. Count even composite $v$. Fix $a$ and the
sign. We have $(a,d)=1$ and a prescribed unit square modulo $d$
for $v^2$. There are $O_\epsilon(d^\epsilon)$ roots modulo $d$,
by at most two per odd prime power, four at two and the Chinese
remainder theorem. The factor $2^{\omega(d)}$ is absorbed by
$d^\epsilon$ after treating finitely many small primes separately.
The positive $v$ lie in an interval of length at most $\sqrt{kd/a}$
by the spacing of the progression and the square-root inequality.
Summing the residue-class counts gives
\[
 \ll_\epsilon d^\epsilon(D+\sqrt{kD/d})=o(k),
\]
since $D\le k^{1-\delta}$ and $d\le2M/(k-1)$.
Each such position costs at most $h$. This proves
\eqref{eq:deficit}, hence \eqref{eq:fourmass} as before.

Now $\sum_i L_i\le k\log k+O(k)$ as before. If $h\ge3\log k$
this and \eqref{eq:fourmass} bound the limiting proportion by
$1/3$ as $\tau\downarrow0$. Otherwise let $t_p=\log p/\log k$
and set
\[
 S_i=\sum_{\substack{p\le\sqrt{k}\\p\mid T_i}}t_p,\quad
 f(s)=\tfrac12(s-1/5)^2,\quad
 g(t)=\max\{t/2+9/80,\,9t/10-43/200\}.
\]
We claim that if $s\ge0$, $1/2<t_j\le1$ and
$s+\sum_jt_j\ge2-\beta$, where $0\le\beta\le1/4$, then
\[
                 f(s)+\sum_j g(t_j)\ge1-\beta .
\]
For at least two entries, use the first line defining $g$:
$f(s)+(2-\beta-s)/2+9/40=1-\beta/2+(s-7/10)^2/2$.
For one entry use the second line and $t_1\ge2-\beta-s$,
obtaining $1-9\beta/10+(s-11/10)^2/2$. For none, $s\ge7/4$
suffices. The two affine functions are thus supporting lines
for different numbers of prime divisors.

For each fixed $0<\tau<1/24$, all but $o(k)$ positions have
$h-L_i-U_i\le\tau h$. At these positions $U_i\le\tau h$ implies
$L_i/\log k\ge2-4\tau$. Apply the claim to $S_i$ and the
$t_p$ for $\sqrt k<p\le k$ dividing $T_i$. The majorant is
nonnegative on all positions.
In the range $h<3\log k$ we have
$\mathbb E S_i=1/2+o(1)$ with uniform measure on the positions.
Indeed omitting primes dividing $d$ costs
$\sum_{p\mid d}(\log p)/p=o(\log k)$ before normalization,
by splitting at $\log k$ and using $\log d=O(\log k)$.
The variance calculation of Theorem~\ref{thm:one} gives
$\mathbb E f(S_i)\le43/400+o(1)$.
The other part of the average is bounded by
\[
 \sum_{\sqrt k<p\le k} g(t_p)(1/p+1/k)
           =\int_{1/2}^1 g(t)\frac{dt}{t}+o(1)
\]
by partial summation. Split at $b$, the intersection of the two
lines, and let $\tau\downarrow0$. This gives the stated expression.
For a rational check $\log(2b)<.4933$ and $\log(1/b)>.1999$
by taking five terms of
$2\sum_{j\ge0}z^{2j+1}/(2j+1)$, $z=(x-1)/(x+1)$ for $\log x$,
with remainder at most $2z^{11}/(11(1-z^2))$.
The displayed strict inequality follows. Finally take
$\tau=1/2000$. In the lower height range the limiting upper
proportion is at most $.443/(1-4\tau)$ by the majorant.
For $h\ge3\log k$ it is at most $1/(3(1-2\tau))$ by
\eqref{eq:fourmass}. Both are strictly less than $4/9-1/2000$.
The threshold may depend on the rate of the little-oh condition
on $B_k$.
\end{proof}

\begin{corollary}\label{cor:fourninths}
For sufficiently large $k$, whenever $|S|\ge4k/9$ and $D(S)\ne0$,
the product is $k$-smooth or has a prime above $k$ of order one,
unconditionally for $M\le k^{3-\delta}$ with fixed $\delta>0$
and under rational $abc$ in general. If $M\ge k^2$ there are
$\gg k$ distinct such primes even after deleting the primes of
$B_k$ as in Theorem~\ref{thm:four}.
\end{corollary}
\begin{proof}[Proof of Corollary~\ref{cor:fourninths}]
Above the threshold use the theorem and the fact that a prime
above $k$ divides at most one term. Below $k^2$ any prime above
$k$ dividing the product occurs just once.
\end{proof}

\section{Consequences for the classifications of Pratt}\label{sec:pratt}
The following statement uses Pratt's preprint~\cite{Pr} as a separate input. It applies to the large-length range and leaves the problem of small exponents at intermediate lengths.

\begin{corollary}\label{cor:pratt}
Assume any one of $\mathcal H_5$, $\mathcal H_4$, or rational $abc$, and assume~\cite[Theorems 1.2, 1.4 and 1.5]{Pr}. For sufficiently large $k$ their conclusions hold for every $\ell\ge2$.
More explicitly, with $q_k'$ the first prime above $k$, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $D_k=Y^\ell$ then either $4\mid k$ and $(\ell,n,d)=(2,-k+1,2)$ or $k$ is an odd square and $(\ell,n,d)=(2,-k+2,2)$.
\item In~\eqref{eq:product} with $S=I_k$, the product is $k$-smooth and the allowed pairs are precisely
\[
\begin{array}{ll}
d=1 &1\le n\le q_k'-k,\quad\text{or }-(q_k'-1)\le n\le-k,\\
d=2 &-(q_k'-2)\le n\le q_k'-2-2(k-1),\quad n\ {\rm odd}.
\end{array}
\]
Here a pair is allowed if the equation holds for some nonzero $b,Y$.
\item If $|S|\ge k-.2k/\log k$ in~\eqref{eq:product}, then $P^+(D(S))\le k$, $d\le3(\log k)^{3/2}$ and $|n|\le k(d+1)$. For $|S|\ge k-k/(\log k)^3$ we have $d\in\{1,2\}$.
\end{enumerate}
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:pratt}]
Let $m=24,21$ or 6 according to the input, using $\rho=.9$ in the third case. Increase the lower threshold for $k$ so that $(\log\log k)^{1/5}\ge m-1$, the retained proportion exceeds $.995$, and all required results apply. Exponents below $m$ are covered directly by Pratt. If $\ell\ge m$, Theorem~\ref{thm:signed} or \ref{thm:abc} forces the retained product to be smooth. Apply Pratt with exponent 2, coefficient $D(S)$ and $Y=1$. This proves (ii) and (iii).

For the converse in (ii), a step-one interval in the list has
all absolute values below $q_k'$. The stated step-two interval
has the same property at both endpoints and hence everywhere.
Every prime divisor is therefore at most $k$, and taking $Y=1$
realizes~\eqref{eq:product}.

For (i) it remains to rule out $\ell\ge m$ in (ii). The prime number theorem~\cite{MV} gives $q_k'/k\to1$ and a prime $r$ between $.6k$ and $.8k$ for sufficiently large $k$. In either step-one interval the absolute values include $r$. In the step-two interval the progression goes from $-k+o(k)$ to $k+o(k)$ through the odd numbers, so it also includes $r$. All absolute values are less than $r^2$. As $2r>k$, there are at most two multiples of $r$ in a progression of length $k$ and step 1 or 2. Thus $v_r(D_k)\in\{1,2\}$, impossible for $\ell\ge m$.
\end{proof}

For positive full products with $b=1$, the remaining lengths for a fixed prime exponent $\ell<m_L$ under $\mathcal H_L$ and Pratt's theorem must have
\[
 35\le k<\max\{k_0,\exp(\exp(\ell^5))\},
\]
where $k_0$ is Pratt's threshold in his Theorem~1.2. These bounds give no practical enumeration of the remaining solutions.

\section{Conclusions}
The bounds 23 and 20 are uniform in the length of a positive primitive progression and concern one individual valuation. Shortening the single-layer interval improves the rate balance but requires a separate specialization of the comparison theorem. At large lengths the omitted-term argument applies without a common exponent. It gives a conditional extension of the exponent range in the signed classifications and, with the separate $abc$ input, a lower bound on the number of indices with a small multiplicity. The open part of Erd\H os problem 672 left by this argument includes intermediate lengths with small prime exponents. An all-length conclusion would require additional arithmetic input there.

Theorem~\ref{thm:four} also gives a range free of any height
hypothesis for the asymptotic deletion problem. The constant $4/9$
is a convenient density, with no claim of optimality.

\section{Code and reproducibility}
Theorem~\ref{thm:four} and Corollary~\ref{cor:fourninths} require
no code. The logarithmic bounds there follow from the displayed series.
The computational supplement~\cite{data} is identified by Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25250981}{10.5281/zenodo.25250981}.
Paths in this section are relative to \path{V/}. From the
archive root run \texttt{bash run.sh --check V} with Python
assertions enabled.

No computation is used in Theorem~\ref{thm:one} or Corollary~\ref{cor:arbitrary}. Both programs are optional arithmetic checks.
\path{intervals.py} recomputes the eighteen intervals and the
two lower margins in \path{intervals.csv}. The program
\path{verify.py} checks the charges, the gains at the breakpoints,
the increments in the prime valuations and each of the $96$
lengths separately for each profile. Its final tests cover the
large-length inequalities and the signed density parameters.
The rational series remainder in the text allows the same
comparisons by hand. The programs neither enumerate progressions
nor verify the spectral comparisons.

\section*{Use of artificial intelligence}
ChatGPT and Codex were used to locate references, explore and review
arguments, check finite calculations and edit the exposition.

\end{document}